\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}{Definition}
\newtheorem{example}{Example}
\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\tr}{^{\mathsf{T}}}
\newcommand{\Id}{\operatorname{Id}}
\newcommand{\rk}{\operatorname{rk}}

\newcommand{\ncl}[1]{\langle\!\langle #1\rangle\!\rangle}

\begin{document}
\raggedbottom

\title[Sharp ordinary cost for rooted word-labelled trees]{Sharp ordinary cost for rooted word-labelled trees}
\author{Fereydoun Memarzanjany}

\date{2 January 2027}

\begin{abstract}
Set the root generator of a word-labelled oriented tree equal to one. The edge relators form an ordered tuple in the free group on the remaining vertices. We count forward Andrews--Curtis moves to the ordered basis. Inverting a row, right multiplying by a distinct row and conjugating by an arbitrary word each cost one. For a fixed rooted shape with $m\ge 2$ edges and root degree $r$, the largest minimum cost over orientations and labels is $3m-r$. One all-negative tuple with labels of length at most six attains this value even with signed donor products on either side and any number of extra free generator--relator pairs restored in place. Across shapes the maximum is $3m-1$. On all-negative tuples the fixed-shape maximum at conjugation price $\lambda\ge 0$ is $2m-r+\lambda m$.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Andrews and Curtis~\cite[\S1, pp.~192--193]{AC1965} asked whether a normally generating $m$-tuple in a free group of rank $m$ always reduces to the ordered free basis by Nielsen operations and conjugations. Their list includes interchanges. Their referee proposed allowing the addition and removal of fresh generator--relator pairs~\cite[p.~192]{AC1965}. See also~\cite[\S1, arXiv pp.~1--2]{MMS2002} for a three-move formulation and~\cite[p.~375, part~(B)]{AK1985} for motivation from four-dimensional topology. We ask how many moves are necessary on a class for which reduction is guaranteed. Fixing the cost of a conjugation is crucial because a single conjugating word can be arbitrarily long.

Finite trees encode deficiency-one presentations in which each edge equates a generator to a conjugate of the generator at the other end. Harlander and Rosebrock~\cite[\S1, arXiv pp.~1--2]{HR2015} trace the use of word labels to Howie's work on ribbon disc complements~\cite{Howie1985}. For the connection to ribbon $2$-knots see~\cite[\S1, arXiv p.~1]{HR2023}. Setting one root generator equal to the identity leaves $m$ rows on $m$ generators. A sweep from the root reduces these rows to the basis, even if a label involves descendants. Related qualitative reductions for unknot diagrams and word conjugators appear in Shehper et al.~\cite[\S9.3, Lemma~15, Theorem~16 and Remark~17, pp.~46--47]{Shehper2024}. Can a different reduction save steps in the worst case, perhaps by borrowing extra rows?

We give a sharp answer for each rooted shape, with the endpoint and prices specified below. The key is that a path minimizing the combined number of inversions and products cannot use a product at the first child of the root. For certain labels, saving even one conjugation forces precisely such a product.

\subsection{The ordered tree problem and cost conventions}\label{subsec:setup}

Fix an integer $m\ge 0$. A \emph{rooted tree shape} of size $m$ is specified by numbering its $m+1$ vertices $0,1,\dots,m$ so that $0$ is the root and each non-root vertex $i\in\{1,\dots,m\}$ has a unique parent $p_i$ preceding it:
\[
  0 \le p_i < i \qquad (1 \le i \le m).
\]
Every abstract finite rooted tree with $m$ edges admits such a parent-before-child numbering (for instance by nondecreasing depth from the root), identifying each edge $\{p_i,i\}$ with its child slot $i\in\{1,\dots,m\}$. Notice in particular that whenever $m\ge 1$, the constraint $0\le p_1<1$ forces
\[
  p_1 = 0,
\]
so slot $1$ always corresponds to a child of the root.

\begin{definition}[Root-deleted word-labelled tree tuples]\label{def:tree-system}
Let $(p_1,\dots,p_m)$ be a rooted tree shape ($0\le p_i<i$), work in the free group $F_m = F(x_1,\dots,x_m)$ on the ordered basis $(x_1,\dots,x_m)$, and put $x_0 = 1 \in F_m$. Given an orientation tuple $\varepsilon = (\varepsilon_1,\dots,\varepsilon_m) \in \{+,-\}^m$ and an arbitrary tuple of label words $w = (w_1,\dots,w_m) \in F_m^m$, define the ordered $m$-tuple $R = (R_1,\dots,R_m) \in F_m^m$ by setting $R_i = R_i^{\varepsilon_i}$, where
\begin{equation}\label{eq:rows}
  R_i^+ = x_i w_i x_{p_i}^{-1} w_i^{-1}, \qquad
  R_i^- = x_{p_i} w_i x_i^{-1} w_i^{-1}.
\end{equation}
Write
\[
  r = \#\{i : p_i = 0\}, \qquad b = m - r = \#\{i : p_i \ne 0\}
\]
for the root degree and the number of non-root edges, and write
\[
  t = \#\{i : \varepsilon_i = -\}, \qquad q = \#\{i : p_i = 0 \text{ and } \varepsilon_i = -\}
\]
for the total number of minus signs and the number of minus signs at children of the root.
\end{definition}

In Definition~\ref{def:tree-system}, each label $w_i$ ranges over the entire free group $F_m$: either endpoint $x_i$ or $x_{p_i}$, inverse letters, and later generators $x_j$ ($j>i$) may appear arbitrarily often. If a pre-deletion tree on $F(\tilde{x}_0,x_1,\dots,x_m)$ carries a label $\tilde{w}_i$, applying the root-erasure homomorphism $\tilde{x}_0\mapsto 1$ yields $w_i\in F_m$. In particular, a pre-deletion label lying in $\langle \tilde{x}_0\rangle$ maps to $w_i=1$, so the identity word must be permitted.

\begin{definition}[Elementary moves, ordered endpoint, and free-pair padding]\label{def:move-cost}
Fix an integer $k\ge 0$, adjoin $k$ fresh generators $y_1,\dots,y_k$ to form the free group $F_{m+k} = F(x_1,\dots,x_m,y_1,\dots,y_k)$ containing $F_m$, and define the $k$-padded start and ordered endpoint tuples in $F_{m+k}^{m+k}$ by
\[
  \widehat{R}_k = (R_1,\dots,R_m,y_1,\dots,y_k), \qquad
  X_{m+k} = (x_1,\dots,x_m,y_1,\dots,y_k).
\]
Equality in the free group $F_{m+k}$ (free reduction and insertion of cancelling pairs) carries zero cost, and the generator basis and row order $1,\dots,m+k$ remain fixed throughout. On an ordered tuple $T = (T_1,\dots,T_{m+k}) \in F_{m+k}^{m+k}$, an elementary move acts on a single receiving row $i\in\{1,\dots,m+k\}$, leaving $T_s$ unchanged for all $s\ne i$:
\begin{enumerate}
  \item \emph{Inversion ($\mathrm{I}$):} replace $T_i$ by $T_i^{-1}$.
  \item \emph{Right product ($\mathrm{P}$):} choose a distinct donor row $j\in\{1,\dots,m+k\}\setminus\{i\}$ and replace $T_i$ by $T_i T_j$.
  \item \emph{Whole-word conjugation ($\mathrm{C}$):} choose an arbitrary element $g\in F_{m+k}$ and replace $T_i$ by $g T_i g^{-1}$.
\end{enumerate}
In the \emph{enlarged signed-product model}, move~(2) is relaxed to allow \emph{signed two-sided products ($\mathrm{P}_{\pm}$)}, replacing $T_i$ by either $T_i T_j^\eta$ or $T_j^\eta T_i$ for any $j\ne i$ and $\eta\in\{+1,-1\}$.

Along a finite forward path from $\widehat{R}_k$ to $X_{m+k}$ (during which intermediate moves may freely modify the padded rows $m+1,\dots,m+k$ and use $y_1,\dots,y_k$ in conjugators, provided all $m+k$ entries of $X_{m+k}$ are restored at the end), write $P,I,C$ for the numbers of product, inversion, and conjugation steps. For a real conjugation weight $\lambda\ge 0$, define $D_{k,\lambda}(R)$ (respectively $D_{k,\lambda}^{\pm}(R)$) to be the minimum of $P + I + \lambda C$ over all forward paths $\widehat{R}_k \to X_{m+k}$ using strict right products $\mathrm{P}$ (respectively signed two-sided products $\mathrm{P}_{\pm}$). Set $D_k(R) = D_{k,1}(R)$ and $D_k^{\pm}(R) = D_{k,1}^{\pm}(R)$, so $D_0(R)$ is the ordinary unit-cost distance to $(x_1,\dots,x_m)$.
\end{definition}

\begin{remark}[Conventions on orientation, endpoint, pricing, and padding]\label{rem:conventions}
Four conventions in Definitions~\ref{def:tree-system} and~\ref{def:move-cost} govern the cost.
\begin{enumerate}
  \item \emph{Orientation versus row inversion.} Reversing orientation changes which endpoint is conjugated. In general $R_i^-$ differs from $(R_i^+)^{-1}=w_i x_{p_i} w_i^{-1}x_i^{-1}$. At the root $R_i^+=x_i$ and $R_i^-=w_i x_i^{-1} w_i^{-1}$, so the two operations agree there exactly when $w_i$ commutes with $x_i$.
  \item \emph{Ordered endpoint.} The target is the literal ordered tuple $X_{m+k}$. Permutations and ambient basis changes are unavailable as moves. We charge for a cyclic rotation performed by conjugation (Example~\ref{ex:cyclic-order}). We count forward paths. For instance, $T_i\mapsto T_i T_j^{-1}$ is available in the strict model by inverting donor $j$, using it and inverting it back. The enlarged model allows this in one step and is symmetric. Since every strict path is also allowed there, $D_{k,\lambda}^{\pm}(R)\le D_{k,\lambda}(R)$. Our upper bounds use strict right products and our lower bounds allow signed products on either side.
  \item \emph{Whole-word conjugation.} A conjugation by any $g\in F_{m+k}$ costs one at $\lambda=1$, as in the ordinary move list of~\cite[p.~2]{Bridson2015}. See also~\cite[\S1]{AC1965} and the unrestricted conjugator in \texttt{AC.Step} of~\cite{SAIR2026}. There is no separate unit move $T_i\mapsto T_i(gT_j^{\pm 1}g^{-1})$. Restricting each conjugation to a basis letter or its inverse gives unbounded worst-case cost for every fixed shape with $m\ge 2$ (Example~\ref{ex:generator-conj}).
  \item \emph{Free-pair stabilization padding versus other stabilizations.} In $D_k(R)$, $k$ balanced free generator--relator pairs $(y_j,y_j)$ are present from start to finish and restored in place. Adjoining empty identity relators $(R_1,\dots,R_m,1,\dots,1)\in F_m^{m+k}$ over a fixed $m$-letter alphabet changes the deficiency. Models that charge separate fees for Tietze creation and deletion steps or drop restored singletons at the endpoint require separate accounting.
\end{enumerate}
\end{remark}

\subsection{Main results}\label{subsec:results}

The sweep of Section~\ref{sec:reduction} gives a finite cost for every input. Below any finite cost bound the nonnegative integers $P+I$ and, for $\lambda>0$, $C$ are bounded. At $\lambda=0$ only $P+I$ matters. Thus the minima exist, including the minima over all finite paddings.

\begin{theorem}\label{thm:main}
For every rooted tree shape of size $m\ge 0$, every padding $k\ge 0$, and every choice of orientations and words $R$ in~\eqref{eq:rows},
\[
  \min P = b, \qquad \min(P + I) = b + t, \qquad D_k^{\pm}(R) \le D_k(R) \le 3b + 2q,
\]
where the minima of $P$ and $P+I$ coincide for strict right products and for signed two-sided products.

For each fixed rooted tree shape with $m\ge 2$ edges and root degree $r$, varying the orientation signs and label words in~\eqref{eq:rows} gives
\[
  \max_R D_k(R) = \max_R \min_{j\ge 0} D_j(R) = 3m - r
\]
for every $k\ge 0$. One all-minus tuple with labels of reduced length at most six (and total reduced relator length $6m+7r-4$) realizes both maxima simultaneously for all $k\ge 0$. All of these conclusions persist if a product step may use either sign of the donor on either side, so $\max_R D_k^{\pm}(R) = \max_R \min_{j\ge 0} D_j^{\pm}(R) = 3m - r$ as well.
\end{theorem}

For the extremal labels the proof of Theorem~\ref{thm:main} combines two lower bounds whose equality conditions conflict at slot $1$.
\begin{itemize}
  \item Lemma~\ref{lem:sign} gives $P+I\ge b+t$ in $\Z^{m+k}$ even for signed additions. A single product sometimes corrects a negative non-root row (Example~\ref{ex:one-step-child}). We charge such rows to distinct intermediate occurrences on other rows. At equality no root child receives a product and no appended row receives a product or inversion. This count imposes no ban on conjugations.
  \item In Section~\ref{sec:affine}, Lemma~\ref{lem:aff} evaluates $F_{m+k}$ in the affine group $E^\times \ltimes E^m$ over the Eisenstein integers $E = \Z[u]$ at the primitive sixth root of unity $u = \exp(\pi\mathrm{i}/3)$, killing the $k$ padded generators. Tracking all $m+k$ rows before restricting to the $m$ original outputs in~\eqref{eq:matrix} shows that when all initial translations lie on the line spanned by $z = (1-K)e_1 + K e_2$ ($K\ge 2$), every path requires $C \ge m-1$, and equality $C = m-1$ forces both a product into row $1$ and the coefficient bound $2^P \ge K$.
\end{itemize}

Corollary~\ref{cor:weighted} gives the maximum across shapes and the all-minus formula at every conjugation price. Proposition~\ref{prop:retained-root} explains where the reduction can fail if one retains the root and adds a word of exponent sum one. Sections~\ref{sec:literature} and~\ref{sec:checks} discuss related results and the extent of verification.

\section{Methodology}\label{sec:methods}

This paper grew out of a research project directed by Fereydoun Memarzanjany.

The project's earlier Carbon investigation produced a qualitative fixed-rank Lean proof and a written upper bound of $3m$ moves. Project records associate this work with Google Gemini~4 Carbon. A subsequent OpenAI Codex investigation, recorded as GPT-6.3 Astra, developed the quantitative results, including the two lower bounds, the short witnesses, the weighted formula and the retained-root permutation example. It also produced the initial exposition and test programs. A separate Astra review of that exposition checked the arguments, tested the rank-two examples in a modular affine image and suggested the single-letter length test and clarifications of the donor and matrix arguments.

Google Gemini~4 Carbon drafted the expanded article, assembled references and developed the Python checks in Section~\ref{sec:checks}. OpenAI GPT-6.3 Astra (Codex, maximum reasoning effort) reviewed that draft, checked proofs, literature and computations, and prepared the present revision, including the corrections to the scope of Proposition~\ref{prop:retained-root}, the formal correspondence and the search description.

The proofs below require no computation or private data. The historical Lean sources, replay records and verification scripts are held in the private project archive. No public release of those files is claimed. Section~\ref{sec:checks} explains the finite checks and the limits of the earlier Lean proof.

\section{Reduction from the root, product order, and sensitivity}\label{sec:reduction}

For the upper bounds in Theorem~\ref{thm:main}, fix $k\ge 0$ and process the original rows $i=1,2,\dots,m$ of $\widehat{R}_k$ in increasing order, leaving the $k$ padded rows $y_1,\dots,y_k$ untouched throughout.

When step $i$ begins, rows $1,\dots,i-1$ have already been reduced to $x_1,\dots,x_{i-1}$. If $p_i = 0$, then $x_{p_i}=1$ and row $i$ is either $R_i^+ = x_i$ (which already equals $x_i$ and requires zero moves) or $R_i^- = w_i x_i^{-1} w_i^{-1}$ (which becomes $w_i x_i w_i^{-1}$ after one inversion and $x_i$ after conjugating by $w_i^{-1}$). Otherwise $1\le p_i < i$, so the distinct parent slot $p_i\ne i$ already holds $a = x_{p_i}$. Writing $x = x_i$ and $w = w_i$, the exact intermediate elements in receiving slot $i$ are:
\begin{align*}
  R_i^+ = x w a^{-1} w^{-1}
  &\;\xrightarrow{\;\mathrm{C}(w^{-1})\;}\; w^{-1} x w a^{-1}
   \;\xrightarrow{\;\mathrm{P}(p_i)\;}\; w^{-1} x w
   \;\xrightarrow{\;\mathrm{C}(w)\;}\; x,\\
  R_i^- = a w x^{-1} w^{-1}
  &\;\xrightarrow{\quad\mathrm{I}\quad}\; w x w^{-1} a^{-1}
   \;\xrightarrow{\;\mathrm{P}(p_i)\;}\; w x w^{-1}
   \;\xrightarrow{\;\mathrm{C}(w^{-1})\;}\; x.
\end{align*}
Here $\mathrm{C}(g)$ denotes conjugation of row $i$ by $g\in F_m\le F_{m+k}$, $\mathrm{I}$ denotes inversion of row $i$, and $\mathrm{P}(p_i)$ denotes strict right multiplication of row $i$ by donor row $p_i$. Every step leaves all rows other than row $i$---in particular the solved parent row $p_i$---unchanged, and the free-group cancellations hold verbatim even when $w_i$ contains $x_i$, $x_{p_i}$, or later letters $x_j$ ($j>i$) arbitrarily many times. Table~\ref{tab:sweep-cases} summarizes the four local cases.

\begin{table}[htbp]
\centering
\caption{Elementary strict moves reducing row $i$ to $x_i$ once all rows $1,\dots,i-1$ hold $x_1,\dots,x_{i-1}$ ($a=x_{p_i}$ when $p_i>0$, $w=w_i$).}\label{tab:sweep-cases}
\begin{tabular}{@{}llllccc@{}}
\toprule
Parent & Sign & Initial row $R_i$ & Sequence on slot $i$ & $P$ & $I$ & $C$ \\
\midrule
$p_i = 0$ & $+$ & $x_i$ & none & $0$ & $0$ & $0$ \\
$p_i = 0$ & $-$ & $w x_i^{-1} w^{-1}$ & $\mathrm{I},\ \mathrm{C}(w^{-1})$ & $0$ & $1$ & $1$ \\
$p_i > 0$ & $+$ & $x_i w a^{-1} w^{-1}$ & $\mathrm{C}(w^{-1}),\ \mathrm{P}(p_i),\ \mathrm{C}(w)$ & $1$ & $0$ & $2$ \\
$p_i > 0$ & $-$ & $a w x_i^{-1} w^{-1}$ & $\mathrm{I},\ \mathrm{P}(p_i),\ \mathrm{C}(w^{-1})$ & $1$ & $1$ & $1$ \\
\bottomrule
\end{tabular}
\end{table}

Summing Table~\ref{tab:sweep-cases} across the $r-q$ positive root edges, $q$ negative root edges, $b-(t-q)$ positive non-root edges, and $t-q$ negative non-root edges (retaining trivial conjugations when $w_i=1$) gives
\[
  P = (b - t + q) + (t - q) = b, \qquad
  I = q + (t - q) = t,
\]
and $C = q + 2(b - t + q) + (t - q) = 2b - t + 2q$, for a total move count of
\[
  P + I + C = b + t + (2b - t + 2q) = 3b + 2q.
\]
Hence $\min P \le b$, $\min(P+I) \le b+t$, and $D_k^{\pm}(R) \le D_k(R) \le 3b + 2q$ for every $m\ge 0$ and $k\ge 0$.

At $m=0$ the tuple $R$ is empty ($r=b=t=q=0$) and costs $0$ for every $k\ge 0$. At $m=1$ we have $p_1=0$ ($r=1$, $b=0$) and $F_1 = \langle x_1\rangle$ is cyclic, so every $w_1\in F_1$ commutes with $x_1^{-1}$. Thus $R_1^+ = x_1$ has cost $0$ and $R_1^- = w_1 x_1^{-1} w_1^{-1} = x_1^{-1}$ has exact cost $1$ for every $k\ge 0$ (as abelianization requires at least one operation and a single inversion suffices). This collapse of conjugation in $F_1$ is the exact reason the worst-case formula $3m-r$ in Theorem~\ref{thm:main} begins at $m\ge 2$ (at $m=1,r=1$, $3m-r=2$ exceeds the true maximum $1$).

More generally, for any $m\ge 0$, consider a finite word-labelled oriented forest having one designated root vertex set equal to $1$ in each connected component and $m$ edges in total. Identifying all component roots into a single vertex $0$ produces a single rooted tree on $m+1$ vertices with the exact same post-deletion rows in $F_m$ (where root degree $r$ is the sum of the component root degrees and labels $w_i\in F_m$ may freely cross between components), so every bound in Theorem~\ref{thm:main} applies verbatim to multi-root forests upon identifying their erased roots.

\subsection{The product minimum and forced parent-before-child order}\label{subsec:product-order}

Pass to the abelianization $F_{m+k}^{\mathrm{ab}} \cong \Z^{m+k}$, writing $e_1,\dots,e_{m+k}$ for the standard coordinate vectors and $e_0 = 0$. Initially, row $i\in\{1,\dots,m\}$ maps to $\pm(e_i - e_{p_i})$ (with $+$ for $\varepsilon_i=+$ and $-$ for $\varepsilon_i=-$), while each appended row $m+s$ ($1\le s\le k$) maps to $e_{m+s}$. At the endpoint $X_{m+k}$, row $\ell$ maps to $e_\ell$ for all $1\le\ell\le m+k$. Conjugations act trivially on $\Z^{m+k}$ and inversions only negate a row vector. Since $e_i - e_{p_i}$ has two nonzero coordinates whenever $p_i\ne 0$ whereas $e_i$ has only one, every row $i$ with $p_i\ne 0$ must receive at least one product step (even under signed two-sided products $\mathrm{P}_{\pm}$). Thus every reducing path satisfies $P \ge b$, establishing $\min P = b$.

Suppose a path achieves the minimum $P = b$. Then each of the $b$ rows with $p_i\ne 0$ receives exactly one product, while root-adjacent rows ($p_i=0$) and appended rows ($>m$) receive no products at all. Consequently, at every instant along the path, each row holds up to sign either its initial abelianized vector or its final basis vector, so every coordinate of every row vector lies in $\{-1,0,1\}$. At the unique product step into row $i$ ($p_i\ne 0$), row $i$ passes from $\sigma_1(e_i - e_{p_i})$ to $\sigma_2 e_i$ for signs $\sigma_1,\sigma_2\in\{\pm 1\}$ (because only inversions and conjugations act on row $i$ thereafter). The signed donor increment $\eta v_j$ ($\eta\in\{\pm 1\}$) must therefore equal
\[
  \eta v_j = \sigma_2 e_i - \sigma_1(e_i - e_{p_i})
  = \begin{cases}
      \sigma_1 e_{p_i}, & \text{if } \sigma_2 = \sigma_1,\\
      \sigma_1(e_{p_i} - 2e_i), & \text{if } \sigma_2 = -\sigma_1.
    \end{cases}
\]
No row can supply $\pm(2e_i - e_{p_i})$ because all coordinates stay in $\{-1,0,1\}$. The donor must therefore hold $\pm e_{p_i}$. Since initial non-root vectors have support of size two and singletons $\pm e_\ell$ are supported on coordinate $\ell$ alone, the donor slot must be $j = p_i$, and if $p_{p_i}\ne 0$ then parent row $p_i$ must already have received its own unique product. Thus any path with $P = b$ executes its $b$ products strictly in a parent-before-child topological order, and conversely every topological order achieves $P = b$ by applying Table~\ref{tab:sweep-cases} once negative root neighbours are inverted and conjugated.

For a general graph on $m+1$ vertices with $m$ edges, connectedness is essential. If a component $V$ misses the root, send its generators to $1\in\Z$ and all others to $0$. This nonzero homomorphism kills every edge word $x_a w x_b^{-1} w^{-1}$ because $a,b$ either both belong to $V$ or both lie outside it. Thus the rows fail to generate normally. A connected graph with these vertex and edge counts is a tree.

\subsection{Sensitivity to the endpoint and conjugation conventions}\label{subsec:sensitivity}

The following examples separate the roles of the marking, the relator representatives and the allowed conjugators.

\begin{example}[Cyclic rotation and change of basis]\label{ex:cyclic-order}
Take the rank-two star $p_1 = p_2 = 0$ ($m=r=2$, $b=0$) with $\varepsilon_1 = \varepsilon_2 = -$, $w_1 = x_2$, and $w_2 = 1$, so
\[
  R = (x_2 x_1^{-1} x_2^{-1},\ x_2^{-1}) \in F_2^2.
\]
Table~\ref{tab:sweep-cases} reduces $R$ to $(x_1,x_2)$ in $3$ moves (two inversions and one conjugation by $x_2^{-1}$). No $2$-move reduction exists for any padding $k\ge 0$: by Lemma~\ref{lem:sign} below, every path satisfies $P + I \ge b + t = 2$, so a $2$-move path would force $C = 0$ and $P + I = 2$. Equality in Lemma~\ref{lem:sign} then forbids all products and all padded-row operations, forcing one inversion on row~$1$ and one inversion on row~$2$, which leaves $(x_2 x_1 x_2^{-1}, x_2) \ne (x_1, x_2)$. Thus $D_k(R) = D_k^{\pm}(R) = 3$ for all $k\ge 0$.
\begin{itemize}
  \item Cyclically rotating the first relator word to $x_1^{-1} x_2^{-1} x_2 = x_1^{-1}$ yields $(x_1^{-1}, x_2^{-1})$, lowering the cost from $3$ to $2$.
  \item With free ambient automorphisms, both tuples have cost zero. The rotated tuple is the inverted basis, of cost two in our model. The original tuple is a basis too, of cost three in our model. Indeed, the substitution $x_1\mapsto x_2 x_1^{-1}x_2^{-1}$, $x_2\mapsto x_2^{-1}$ is an involution. Likewise $(x_1,x_2x_1^{-1})$ is a basis and takes exactly one product to reach our ordered endpoint by Section~\ref{subsec:product-order}.
\end{itemize}
\end{example}

\begin{example}[Whole-word versus single-generator conjugation]\label{ex:generator-conj}
For any integer $N\ge 1$, take the rank-two negative star $p_1=p_2=0$ with $w_1 = x_2^N$ and $w_2 = 1$:
\[
  R^{(N)} = (x_2^N x_1^{-1} x_2^{-N},\ x_2^{-1}).
\]
The proof of Example~\ref{ex:cyclic-order} gives $D_k(R^{(N)})=3$ for every $N\ge 1$ and $k\ge 0$. Now restrict conjugators to generators and their inverses as in move $\mathrm{AC3}$ of~\cite[\S2, p.~6]{Shehper2024}. Reverse a reducing path in the signed model, starting from $X_{2+k}$. Every inverse step is still allowed. Let $M_s$ be the largest reduced row length after $s$ reverse steps. Then $M_0=1$, and $M_s\le\max(M_{s-1}+2,2M_{s-1})$ by examining inversions, single-letter conjugations and products. Substituting successive upper bounds gives
\[
  M_s \le 3 \cdot 2^{s-1} \qquad (s \ge 1),
\]
independently of $k$. For $N=12$ the required length is $25>24\ge M_4$. In general one needs at least $1+\log_2((2N+1)/3)$ steps. The same length argument applies on every shape with $m\ge 2$ by taking the minus sign and $w_1=x_2^N$ at the first root child, regardless of the other rows.
\end{example}

\section{A lower bound that charges inversions}\label{sec:sign}

Before proving $\min(P+I) = b+t$, we note why one cannot simply charge two operations directly to each negative non-root row.

\begin{example}[A negative child corrected in one operation]\label{ex:one-step-child}
On the rank-two path $p_1=0, p_2=1$ with $w_1=w_2=1$ and $\varepsilon_1=\varepsilon_2=-$, start from $R = (x_1^{-1}, x_1 x_2^{-1})$. Right multiply row~$1$ twice by row~$2$ to obtain $x_2^{-1} x_1 x_2^{-1}$, then invert row~$1$ so that row~$1$ holds the donor word $x_2 x_1^{-1} x_2$ (with abelianized vector $2e_2 - e_1$). A \emph{single} right multiplication of row~$2$ by row~$1$ now transforms row~$2$ directly from $x_1 x_2^{-1}$ into $(x_1 x_2^{-1})(x_2 x_1^{-1} x_2) = x_2$, without row~$2$ ever receiving an inversion or a second product. Inverting row~$1$ back to $x_2^{-1} x_1 x_2^{-1}$, right multiplying row~$1$ twice by $x_2$ to get $x_2^{-1} x_1 x_2$, and conjugating row~$1$ by $x_2$ reaches $(x_1,x_2)$ in $8$ moves ($P=5$, $I=2$, $C=1$, so $P+I = 7 > 3 = b+t$). Here the extra operations needed to pay for row~$2$'s sign reversal were performed earlier and later on donor row~$1$.
\end{example}

The following lemma accounts globally for arbitrarily nested donor chains of this kind across all $m+k$ coordinates.

\begin{lemma}\label{lem:sign}
For every rooted tree shape of size $m\ge 0$, every padding $k\ge 0$, and every tuple $R$ in~\eqref{eq:rows}, every path from $\widehat{R}_k$ to $X_{m+k}$ (including paths using signed two-sided products $\mathrm{P}_{\pm}$) satisfies
\[
  P + I \ge b + t.
\]
In case of equality $P + I = b + t$, no row adjacent to the root ($p_i = 0$) receives a product, and no appended row ($m+1,\dots,m+k$) receives a product or an inversion.
\end{lemma}

\begin{proof}
Project the entire path to the abelianization $\Z^{m+k}$, retaining all $m+k$ coordinates, and suppress all conjugations (which act as the identity on $\Z^{m+k}$). What remains is a sequence of $N = P + I$ operations at discrete step times $1,2,\dots,N$, each either negating a single row or adding $\eta v_d$ ($\eta\in\{\pm 1\}$) from a distinct donor row $d$ to a receiving row. Because each operation multiplies the $(m+k)\times(m+k)$ integer row matrix on the left by an elementary matrix in $\mathrm{GL}_{m+k}(\Z)$ and the final matrix at $X_{m+k}$ is $\Id_{m+k}$, the row matrix lies in $\mathrm{GL}_{m+k}(\Z)$ at every step. In particular, every row vector at every time is primitive in $\Z^{m+k}$.

For each row index $\ell\in\{1,\dots,m+k\}$, let $s_\ell \ge 0$ be the number of operations (out of $N = P+I$) whose receiving slot is $\ell$. Call row $\ell$ \emph{active} if $s_\ell \ge 1$ and \emph{repeated} if $s_\ell \ge 2$, and let $A$ and $B$ denote the numbers of active and repeated rows, respectively. If row $\ell$ is active and its operations occur at step times $1 \le \tau_{\ell,1} < \tau_{\ell,2} < \dots < \tau_{\ell,s_\ell} \le N$, then row $\ell$ has $s_\ell - 1$ \emph{internal occurrences}, namely the open step intervals
\[
  \mathcal{O}_{\ell,u} = (\tau_{\ell,u},\ \tau_{\ell,u+1}) \qquad (1 \le u \le s_\ell - 1)
\]
between successive operations on row $\ell$. Throughout $\mathcal{O}_{\ell,u}$, row $\ell$ holds a constant vector $v(\mathcal{O}_{\ell,u}) \in \Z^{m+k}$. We distinguish occurrences $(\ell,u)$ as combinatorial intervals even when their vectors coincide. Across all rows there are $\sum_{\ell : s_\ell\ge 1} (s_\ell - 1) = (P + I) - A$ internal occurrences. For each of the $B$ repeated rows ($s_\ell\ge 2$), \emph{reserve} its last internal occurrence $\mathcal{O}_{\ell,s_\ell - 1}$. This leaves exactly $(P + I) - A - B$ unreserved internal occurrences.

Let $\mathcal{D} = \{i \in \{1,\dots,m\} : p_i \ne 0,\ \varepsilon_i = -,\ s_i = 1\}$, and put $D = |\mathcal{D}|$. We construct an injection $\Psi$ from $\mathcal{D}$ into the set of unreserved internal occurrences, which will yield $(P + I) - A - B \ge D$.

Fix $i \in \mathcal{D}$. Row $i$ starts at $e_{p_i} - e_i$ (with $1 \le p_i < i \le m$), ends at $e_i$, and receives only one operation, at step time $t_0 = \tau_{i,1}$. That operation cannot be negation, since $-(e_{p_i} - e_i) = e_i - e_{p_i} \ne e_i$, so it is a signed addition $(e_{p_i} - e_i) + \eta_1 w^{(1)} = e_i$ ($\eta_1 \in \{\pm 1\}$) from some donor row $j_1 \ne i$ holding the actual current donor vector
\[
  w^{(1)} = \eta_1(2e_i - e_{p_i}).
\]
No initial vector $\pm(e_\ell - e_{p_\ell})$ or $e_{m+s}$ and no final vector $e_\ell$ has any coordinate of absolute value $2$, whereas $|w^{(1)}_i| = 2$. Hence donor row $j_1$ at step $t_0$ has already been modified before $t_0$ and must be modified again after $t_0$. Thus $t_0$ lies in a unique internal occurrence $\mathcal{O}_1$ of row $j_1$ with $v(\mathcal{O}_1) = w^{(1)}$. Moreover, $j_1 \ne i$ (as $s_i=1$ leaves row $i$ with zero internal occurrences), and since $p_i < i$, every coordinate $\ell > i$ of $w^{(1)}$ is zero.

Proceed inductively: suppose at stage $r\ge 1$ we are at an internal occurrence $\mathcal{O}_r = (\tau_{j_r,u_r},\tau_{j_r,u_r+1})$ of row $j_r$ containing step time $t_{r-1} \in \mathcal{O}_r$, with actual row vector $w^{(r)} = v(\mathcal{O}_r)$ satisfying:
\begin{enumerate}
  \item $j_r \notin \{i, j_1, \dots, j_{r-1}\}$,
  \item $|w^{(r)}_i| = 2$, and
  \item for every coordinate $\ell > i$, $w^{(r)}_\ell = 0$ if $\ell \notin \{j_1,\dots,j_{r-1}\}$ and $|w^{(r)}_\ell| = 1$ if $\ell \in \{j_1,\dots,j_{r-1}\}$.
\end{enumerate}
If $\mathcal{O}_r$ is unreserved, stop and define $\Psi(i) = \mathcal{O}_r$. Otherwise $\mathcal{O}_r$ is reserved, meaning $u_r = s_{j_r} - 1$ and the very next operation on row $j_r$, at step time $t_r = \tau_{j_r,s_{j_r}} > t_{r-1}$, is the \emph{final} operation on row $j_r$, carrying its actual vector $w^{(r)}$ directly to its endpoint vector $e_{j_r}$. Because $|w^{(r)}_i| = 2$, $w^{(r)} \ne -e_{j_r}$, so step $t_r$ cannot be negation. Thus step $t_r$ adds $\eta_{r+1} w^{(r+1)}$ ($\eta_{r+1}\in\{\pm 1\}$) from a donor row $j_{r+1} \ne j_r$, where the actual donor vector $w^{(r+1)}$ held by row $j_{r+1}$ at step $t_r$ is the signed difference between the final singleton $e_{j_r}$ and the actual current donor vector $w^{(r)}$:
\[
  w^{(r+1)} = \eta_{r+1}\bigl(e_{j_r} - w^{(r)}\bigr).
\]
Since $j_r \ne i$, $(e_{j_r})_i = 0$, so $|w^{(r+1)}_i| = |w^{(r)}_i| = 2$. Therefore $w^{(r+1)}$ is neither an initial nor a final vector, placing donor row $j_{r+1}$ at step $t_r$ inside a unique internal occurrence $\mathcal{O}_{r+1}$ with $v(\mathcal{O}_{r+1}) = w^{(r+1)}$. Again $j_{r+1} \ne i$ because row $i$ has no internal occurrences, and for every $1 \le q \le r$ we have $\tau_{j_q,s_{j_q}} = t_q \le t_r < \tau_{j_{r+1},s_{j_{r+1}}}$, so $j_{r+1} \notin \{j_1,\dots,j_r\}$. Finally, for every $\ell > i$: if $\ell = j_r$, invariant~(3) gave $w^{(r)}_{j_r} = 0$ (as $j_r \notin \{j_1,\dots,j_{r-1}\}$), whence $|w^{(r+1)}_{j_r}| = |\eta_{r+1}(1 - 0)| = 1$. If $\ell \ne j_r$, then $(e_{j_r})_\ell = 0$ and $|w^{(r+1)}_\ell| = |w^{(r)}_\ell|$, preserving~(1)--(3) at stage $r+1$.

Because the step times $1 \le t_0 < t_1 < \dots \le N$ increase strictly, the process terminates at an unreserved internal occurrence $\Psi(i) = \mathcal{O}_r$. By~(2)--(3), the vector $v(\Psi(i)) = w^{(r)}$ determines its starting index $i$ uniquely as
\[
  i = \max\bigl\{\ell \in \{1,\dots,m+k\} : |v(\Psi(i))_\ell| \ge 2\bigr\}.
\]
Distinct indices $i \ne i'$ in $\mathcal{D}$ therefore map to occurrences with distinct vectors, and hence to distinct unreserved internal occurrences $\Psi(i) \ne \Psi(i')$.

Consequently $(P + I) - A - B \ge D$, that is, $P + I \ge A + B + D$. All $b$ rows away from the root ($p_i\ne 0$) and all $q$ negative root neighbours ($p_i=0, \varepsilon_i=-$) differ initially from their final basis vectors, so all $b + q$ of them are active and $A \ge b + q$. Each of the $t - q$ negative rows away from the root ($p_i\ne 0, \varepsilon_i=-$) is active, hence has either $s_i \ge 2$ (counted in $B$) or $s_i = 1$ (counted in $D$), giving $B + D \ge t - q$. Therefore
\[
  P + I \ge A + B + D \ge (b + q) + (t - q) = b + t.
\]
If equality $P + I = b + t$ holds, then $A = b + q$ and $B + D = t - q$. From $A = b + q$, every positive root neighbour ($p_i=0,\varepsilon_i=+$) and every appended row ($m+1,\dots,m+k$) is inactive ($s_\ell=0$, receiving neither product nor inversion). From $B + D = t - q$, every repeated row is a negative non-root row. Hence every negative root neighbour ($p_i=0,\varepsilon_i=-$) has $s_i = 1$. Its single operation takes $-e_i$ directly to $e_i$, which must be negation because a signed addition $-e_i + \eta w = e_i$ would require a donor vector $w = \pm 2e_i$, violating primitivity of the rows in $\mathrm{GL}_{m+k}(\Z)$. Thus no root-adjacent row receives a product.
\end{proof}

\section{Counting conjugations by an affine action}\label{sec:affine}

Fix $m\ge 2$ and $k\ge 0$. Set $u = \exp(\pi\mathrm{i}/3) \in \C$, so $u^2 - u + 1 = 0$, $u^3 = -1$, $u^{-1} = 1 - u = \bar{u}$, and $u(1-u) = 1$. Work over the Eisenstein integer ring $E = \Z[u] \subset \C$. Its unit group is the cyclic group of sixth roots of unity $E^\times = \{\pm 1, \pm u, \pm u^2\}$, and every nonzero element $a + b u \in E \setminus \{0\}$ ($a,b\in\Z$) has squared Euclidean modulus
\[
  |a + b u|^2 = (a + b u)(a + b \bar{u}) = a^2 + a b + b^2
  = \Bigl(a + \frac{b}{2}\Bigr)^2 + \frac{3}{4} b^2 \ge 1.
\]

Let $e_1,\dots,e_m \in E^m \subset \C^m$ denote the standard basis column vectors, and form the semidirect-product affine group $E^\times \ltimes E^m$ with multiplication and inverse
\[
  (s, v)(t, w) = (s t,\ v + s w), \qquad (s, v)^{-1} = (s^{-1},\ -s^{-1} v).
\]
Define a group homomorphism $\Phi \colon F_{m+k} \to E^\times \ltimes E^m$ on the free basis by
\[
  \Phi(x_i) = (u, e_i) \quad (1 \le i \le m), \qquad
  \Phi(y_j) = (1, 0) \quad (1 \le j \le k).
\]
Let $\mathbf{1} = (1,\dots,1)\tr \in E^m$ be the column of ones. For every word $g \in F_{m+k}$ with $\Phi(g) = (s, v)$, the scalar part $s$ lies in $E^\times$ and the coordinate sum of the translation part $v$ satisfies
\[
  \mathbf{1}\tr v = \frac{1 - s}{1 - u}.
\]
Indeed, this identity holds on each generator $x_i$ ($\mathbf{1}\tr e_i = 1 = (1-u)/(1-u)$) and $y_j$ ($0 = (1-1)/(1-u)$), and is preserved by multiplication,
\[
  \mathbf{1}\tr(v + s w) = \frac{1-s}{1-u} + s\,\frac{1-t}{1-u} = \frac{1 - s t}{1-u},
\]
and by inversion. Conjugating an element $(t,w)$ by $(s,v)$ gives
\[
  (s,v)(t,w)(s,v)^{-1} = \bigl(t,\ (1-t)v + s w\bigr),
\]
which leaves the scalar part $t$ unchanged. Hence both the old translation $w$ and the new translation $w' = (1-t)v + s w$ have coordinate sum $(1-t)/(1-u)$, and their difference $w' - w \in E^m$ has coordinate sum $\mathbf{1}\tr(w' - w) = 0$.

Keeping all $m$ translation coordinates ensures that a single conjugation move---no matter how long the conjugating word $g\in F_{m+k}$ or how heavily it uses the $k$ padded generators---changes only one row's translation and introduces at most one new difference vector, while subsequent products can only form unit-weighted linear combinations of previously generated differences.

\begin{lemma}\label{lem:aff}
Let $m\ge 2$ and $k\ge 0$. Suppose the translation vectors of all initial rows $R_1,\dots,R_m$ under $\Phi$ are $E$-multiples of the column vector
\[
  z = (1 - K) e_1 + K e_2 \in E^m,
\]
where $K\ge 2$ is an integer. Then every path from $\widehat{R}_k$ to $X_{m+k}$ (including paths using signed two-sided products $\mathrm{P}_{\pm}$) satisfies $C \ge m - 1$. Moreover, if $C = m - 1$, then the first row must receive at least one product and $2^P \ge K$.
\end{lemma}

\begin{proof}
Track the affine images $\Phi(T_i) = (s_i, v_i) \in E^\times \times E^m$ across all $m + k$ rows of the tuple $T = (T_1,\dots,T_{m+k})$, stacking the transposed translation rows $v_i\tr \in E^{1\times m}$ into the $(m+k)\times m$ matrix $\widetilde{V} \in E^{(m+k)\times m}$. At the $\ell$-th conjugation move along the path ($1\le \ell\le C$, acting on some receiving row $i_\ell \in \{1,\dots,m+k\}$), record the actual translation change as the $1\times m$ row vector
\[
  \delta_\ell = \bigl(v_{i_\ell}^{\mathrm{new}} - v_{i_\ell}^{\mathrm{old}}\bigr)\tr \in E^{1\times m}.
\]
Because the $k$ padded initial rows $y_1,\dots,y_k$ map to $(1,0) = (1, 0\cdot z)$, every row of the initial $(m+k)\times m$ matrix $\widetilde{V}^{(0)}$ is an $E$-multiple of $z\tr$. We verify by induction along the path that after $c$ conjugations ($0\le c\le C$) and $p$ products ($0\le p\le P$) have occurred, stacking $\delta_1,\dots,\delta_c$ as the rows of $\Delta^{(c)} \in E^{c\times m}$, there exist a column vector $\tilde{\alpha} \in E^{m+k}$ and an $(m+k)\times c$ coefficient matrix $\widetilde{B} \in E^{(m+k)\times c}$ satisfying the $(m+k)$-row identity
\[
  \widetilde{V} = \tilde{\alpha} z\tr + \widetilde{B} \Delta^{(c)},
\]
such that $|\widetilde{B}_{i,\ell}| \le 2^p$ for all $1\le i\le m+k$ and $1\le \ell\le c$, and $|\widetilde{B}_{1,\ell}| \in \{0,1\}$ for all $1\le \ell\le c$ so long as row~$1$ has received no product:
\begin{itemize}
  \item At the $(c+1)$-st conjugation, acting on row $i \in \{1,\dots,m+k\}$, row $i$ of $\widetilde{V}$ changes by $+\delta_{c+1}$ while all other rows stay fixed. Keeping $\tilde{\alpha}$ and the existing columns of $\widetilde{B}$ unchanged and appending the $(c+1)$-st unit column $\tilde{e}_i \in E^{m+k}$ to $\widetilde{B}$ (with $1$ in row $i$ and $0$ elsewhere) adds $\tilde{e}_i \delta_{c+1}$ and preserves the identity and modulus bounds. No linear independence among $\delta_1,\dots,\delta_{c+1}$ is assumed.
  \item An inversion on row $i$ sends $(s_i,v_i)\mapsto (s_i^{-1}, -s_i^{-1} v_i)$, scaling row $i$ of $\widetilde{V}$, $\tilde{\alpha}_i$, and row $i$ of $\widetilde{B}$ by the unit $-s_i^{-1} \in E^\times$ ($|-s_i^{-1}|=1$), preserving every entry modulus.
  \item A signed right or left product on row $i$ from donor row $j\ne i$ with donor value $(t_d,w_d) = \Phi(T_j^\eta)$ ($\eta\in\{\pm 1\}$, so $w_d\tr = \zeta_d \widetilde{V}_{j,*}$ with $\zeta_d = 1$ for $\eta=+1$ and $\zeta_d = -s_j^{-1}$ for $\eta=-1$) replaces $\widetilde{V}_{i,*}$ either by $\widetilde{V}_{i,*} + (s_i \zeta_d)\widetilde{V}_{j,*}$ (right product) or by $t_d \widetilde{V}_{i,*} + \zeta_d \widetilde{V}_{j,*}$ (left product). In both cases $\widetilde{V}_{i,*}^{\mathrm{new}} = \xi_1 \widetilde{V}_{i,*} + \xi_2 \widetilde{V}_{j,*}$ with units $\xi_1,\xi_2 \in E^\times$. Updating $\tilde{\alpha}_i$ and $\widetilde{B}_{i,*}$ by the same unit combination increases moduli in row $i$ to at most $2^p + 2^p = 2^{p+1}$ and leaves row~$1$ untouched whenever $i\ne 1$.
\end{itemize}

At the endpoint $X_{m+k} = (x_1,\dots,x_m,y_1,\dots,y_k)$, the top $m$ rows of $\widetilde{V}$ form $\Id_m$ and the bottom $k$ rows vanish. Writing $\Delta = \Delta^{(C)} \in E^{C\times m}$ and restricting the $(m+k)$-row decomposition to its first $m$ rows---letting $\alpha \in E^m$ and $B \in E^{m\times C}$ denote the top $m$ rows of $\tilde{\alpha}$ and $\widetilde{B}$---gives
\begin{equation}\label{eq:matrix}
  \Id_m = \alpha z\tr + B \Delta, \qquad \Delta_{\ell,*} = \delta_\ell.
\end{equation}
Each row $\delta_\ell$ has coordinate sum zero ($\Delta \mathbf{1} = 0$), while $z\tr \mathbf{1} = (1-K) + K = 1$. Multiplying~\eqref{eq:matrix} on the right by $\mathbf{1}$ therefore yields $\mathbf{1} = \alpha(1) + 0 = \alpha$, so
\[
  \Id_m - \mathbf{1} z\tr = B \Delta.
\]
Over $\C$, $\mathbf{1} z\tr$ is a rank-$1$ idempotent, so $\Id_m - \mathbf{1} z\tr$ has rank $m - 1$ and image $\ker(z\tr) \subset \C^m$. Consequently $C \ge \rk_\C(B\Delta) = m - 1$.

Suppose $C = m - 1$. Then the $m-1$ columns of $B \in E^{m\times(m-1)}$ must span the $(m-1)$-dimensional hyperplane $\ker(z\tr)$. Every column $v = (v_1,\dots,v_m)\tr \in E^m$ of $B$ therefore satisfies $z\tr v = (1-K)v_1 + K v_2 = 0$, that is,
\[
  v_1 = K(v_1 - v_2).
\]
Because the first row of $\Id_m - \mathbf{1} z\tr$ is $e_1\tr - z\tr = K(e_1\tr - e_2\tr) \ne 0$, at least one column $v$ of $B$ has $v_1 \ne 0$. Then $v_1 - v_2 \in E \setminus \{0\}$ has Euclidean modulus $|v_1 - v_2| \ge 1$, forcing
\[
  2^P \ge |v_1| = K |v_1 - v_2| \ge K.
\]
In particular $|v_1| \ge K \ge 2 > 1$. Without a product into row~$1$, every entry in the first row of $\widetilde{B}$ (and hence $v_1$) would have modulus $0$ or $1$, a contradiction. Thus row~$1$ must receive a product and $2^P \ge K$.
\end{proof}

\section{Extremal labels, weighted prices, and retained roots}\label{sec:extremal}

To attain the shape bound for $m\ge 2$, choose all minus orientations ($\varepsilon_i = -$ for all $1\le i\le m$, so $t=m$ and $q=r$). Recall that $p_1 = 0$, so the root-adjacent indices $\{i : p_i = 0\}$ partition into $\{1\}$ and $\{i > 1 : p_i = 0\}$. For any integer $K\ge 2$, define $h \in F_m$ and the label tuple $w(K) = (w_1,\dots,w_m) \in F_m^m$ by
\begin{equation}\label{eq:witness}
  h = x_1 (x_2 x_1^{-1})^{K-1} x_2, \qquad
  w_i = \begin{cases}
    h, & i = 1,\\
    h x_i x_1, & i > 1,\ p_i = 0,\\
    x_i x_{p_i}, & p_i \ne 0,
  \end{cases}
\end{equation}
and let $R(K) = (R_1^-,\dots,R_m^-) \in F_m^m$ be the resulting all-minus tuple in~\eqref{eq:rows}.

Let us compute $\Phi(R_i^-)$ for each $1\le i\le m$. First, for any indices $a,b \in \{1,\dots,m\}$, we have $\Phi(x_a x_b) = (u,e_a)(u,e_b) = (u^2, e_a + u e_b)$, so conjugating $\Phi(x_a) = (u,e_a)$ by $\Phi(x_a x_b)$ produces scalar part $u$ and translation part
\[
  (1 - u)(e_a + u e_b) + u^2 e_a = (u^2 - u + 1) e_a + u(1 - u) e_b = e_b,
\]
since $u^2 - u + 1 = 0$ and $u(1-u) = 1$. Thus $\Phi(x_a x_b)$ conjugates $\Phi(x_a)$ to $\Phi(x_b)$. Next, observe that
\[
  h x_1^{-2} = x_1 (x_2 x_1^{-1})^K x_1^{-1} \quad\text{in } F_m.
\]
Because $\Phi(x_2 x_1^{-1}) = (u,e_2)(u^{-1},-u^{-1}e_1) = (1, e_2 - e_1)$ is a pure translation, $\Phi\bigl((x_2 x_1^{-1})^K\bigr) = \bigl(1, K(e_2 - e_1)\bigr)$, and conjugating by $\Phi(x_1) = (u,e_1)$ gives $\Phi(h x_1^{-2}) = \bigl(1, u K(e_2 - e_1)\bigr)$. Since $x_1^{-2}$ commutes with $x_1$, conjugating $\Phi(x_1)$ by $\Phi(h)$ agrees with conjugating $\Phi(x_1) = (u,e_1)$ by $\bigl(1, u K(e_2 - e_1)\bigr)$, which yields scalar part $u$ and translation part
\[
  (1 - u) u K (e_2 - e_1) + e_1 = K(e_2 - e_1) + e_1 = (1 - K) e_1 + K e_2 = z.
\]
Consequently:
\begin{itemize}
  \item For $p_i \ne 0$, $w_i = x_i x_{p_i}$ conjugates $\Phi(x_i)$ to $\Phi(x_{p_i})$, so $\Phi(w_i x_i^{-1} w_i^{-1}) = \Phi(x_{p_i})^{-1}$ and $\Phi(R_i^-) = \Phi(x_{p_i})\Phi(x_{p_i})^{-1} = (1, 0) = (1, 0\cdot z)$.
  \item For $i = 1$ ($p_1 = 0$, $x_{p_1} = 1$), $w_1 = h$ conjugates $\Phi(x_1)$ to $(u,z)$, so $\Phi(R_1^-) = \Phi(h x_1^{-1} h^{-1}) = (u,z)^{-1} = (u^{-1}, -u^{-1} z)$.
  \item For $i > 1$ with $p_i = 0$ ($x_{p_i} = 1$), $w_i = h(x_i x_1)$ first sends $\Phi(x_i)$ to $\Phi(x_1)$ via $x_i x_1$ and then sends $\Phi(x_1)$ to $(u,z)$ via $h$, giving $\Phi(R_i^-) = (u,z)^{-1} = (u^{-1}, -u^{-1} z)$ as well.
\end{itemize}
Every initial row of $R(K)$ therefore has translation vector proportional to $z$, verifying the hypothesis of Lemma~\ref{lem:aff} for every $K\ge 2$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For arbitrary $m\ge 0$, $k\ge 0$, and $R$ in~\eqref{eq:rows}, Section~\ref{sec:reduction} and Lemma~\ref{lem:sign} establish $\min P = b$, $\min(P+I) = b+t$, and $D_k^{\pm}(R) \le D_k(R) \le 3b + 2q \le 3(m-r) + 2r = 3m - r$ (since $b=m-r$ and $q\le r$).

Now fix a shape with $m\ge 2$ and root degree $r$, and set $R = R(2)$ from~\eqref{eq:witness} at $K = 2$. Here $t = m$ and $q = r$, so $d := b + t = 2m - r$. Take any padding $k\ge 0$ and any reducing path from $\widehat{R}_k$ to $X_{m+k}$ in the enlarged signed-product model $\mathrm{P}_{\pm}$. Lemma~\ref{lem:sign} gives $P + I \ge 2m - r$ and Lemma~\ref{lem:aff} gives $C \ge m - 1$. If $P + I + C < 3m - r$, then because $P,I,C$ are integers we must have simultaneous equality
\[
  P + I = 2m - r \qquad\text{and}\qquad C = m - 1.
\]
Because $p_1 = 0$, row~$1$ is adjacent to the root, so equality $P + I = b + t$ in Lemma~\ref{lem:sign} forbids any product into row~$1$. On the other hand, equality $C = m - 1$ in Lemma~\ref{lem:aff} requires at least one product into row~$1$. This contradiction proves $P + I + C \ge 3m - r$, whence $D_k(R(2)) \ge D_k^{\pm}(R(2)) \ge 3m - r$ for every $k\ge 0$ simultaneously. The upper bound $3b + 2q = 3m - r$ from Section~\ref{sec:reduction} matches this lower bound, proving
\[
  \max_R D_k(R) = \max_R D_k^{\pm}(R) = \max_R \min_{j\ge 0} D_j(R) = \max_R \min_{j\ge 0} D_j^{\pm}(R) = 3m - r.
\]
At $K=2$, $h = x_1 x_2 x_1^{-1} x_2$ is freely reduced of length~$4$, each remaining root label $h x_i x_1$ ($i>1, p_i=0$) is freely reduced of length~$6$ (including when $i=2$), and each non-root label $x_i x_{p_i}$ ($1\le p_i < i$) has reduced length~$2$. No adjacent letters cancel in $R_1^- = h x_1^{-1} h^{-1}$ (length~$9$), in $R_i^- = (h x_i x_1) x_i^{-1} (x_1^{-1} x_i^{-1} h^{-1})$ for $i>1, p_i=0$ (length~$13$), or in $R_i^- = x_{p_i}(x_i x_{p_i}) x_i^{-1} (x_{p_i}^{-1} x_i^{-1})$ for $p_i\ne 0$ (length~$6$), so the total reduced relator length is $9 + 13(r-1) + 6(m-r) = 6m + 7r - 4$.
\end{proof}

Both assertions of Lemma~\ref{lem:aff} at $C = m-1$ combine to determine the rank-$m$ global extremum across shapes and the exact weighted conjugation cost for every price $\lambda\ge 0$.

\begin{corollary}\label{cor:weighted}
Across all rooted tree shapes of rank $m\ge 2$ in~\eqref{eq:rows}, the largest minimum ordinary cost (and largest $\min_{j\ge 0} D_j^{\pm}(R)$) is $3m - 1$, attained whenever $r = 1$ using labels of reduced length at most four and total reduced input length $6m + 3$.

Furthermore, for a fixed rooted tree shape with $m\ge 2$ edges and root degree $r$, all minus signs, and every real conjugation price $\lambda \ge 0$, varying the word labels $w\in F_m^m$ gives
\[
  \max_{w\in F_m^m} D_{k,\lambda}(R) = \max_{w\in F_m^m} \min_{j\ge 0} D_{j,\lambda}^{\pm}(R) = 2m - r + \lambda m
\]
for every $k\ge 0$ (attained by a single witness for all $k\ge 0$ at each fixed $\lambda\ge 0$, using $K=2$ for $0\le\lambda\le 1$ and larger $K$ when $\lambda > 1$).
\end{corollary}

\begin{proof}
Since $1 \le r \le m$ for every shape with $m\ge 2$, $\max_r (3m - r) = 3m - 1$, attained at $r = 1$ (where $\{i>1 : p_i=0\}$ is empty, so $|w_1|=4$, $|w_i|=2$ for $i\ge 2$, and $6m + 7(1) - 4 = 6m + 3$).

For the weighted statement on an all-minus shape ($t=m, q=r$), the procedure of Section~\ref{sec:reduction} uses $P = m-r$, $I = m$, and $C = (m-r) + r = m$, establishing $D_{k,\lambda}^{\pm}(R) \le D_{k,\lambda}(R) \le (m-r) + m + \lambda m = 2m - r + \lambda m$ for all $w\in F_m^m$ and $k\ge 0$. For the matching lower bound across all $k\ge 0$:
\begin{itemize}
  \item If $0 \le \lambda \le 1$, use $R(2)$. Along any $\mathrm{P}_{\pm}$-path for any $k\ge 0$, Lemma~\ref{lem:sign} gives $P+I \ge 2m-r$ and Lemma~\ref{lem:aff} gives $C \ge m-1$. If $C \ge m$, then $P + I + \lambda C \ge 2m - r + \lambda m$. If $C = m-1$, then as in the proof of Theorem~\ref{thm:main}, Lemma~\ref{lem:aff} forces a product into row~$1$, preventing equality $P+I = 2m-r$ in Lemma~\ref{lem:sign}. Hence $P+I \ge 2m - r + 1$, and because $\lambda \le 1$,
  \[
    P + I + \lambda C \ge (2m - r + 1) + \lambda(m - 1) = 2m - r + \lambda m + (1 - \lambda) \ge 2m - r + \lambda m.
  \]
  \item If $\lambda > 1$, choose an integer $K > 2^{2m - r + \lambda}$ (note $K > 2^3 = 8 \ge 2$) and use $R(K)$. Along any $\mathrm{P}_{\pm}$-path for any $k\ge 0$, Lemma~\ref{lem:aff} gives $C \ge m-1$ (saving two or more conjugations is impossible). If $C \ge m$, Lemma~\ref{lem:sign} gives $P + I + \lambda C \ge 2m - r + \lambda m$. If $C = m-1$, Lemma~\ref{lem:aff} forces $2^P \ge K > 2^{2m - r + \lambda}$, so $P > 2m - r + \lambda$ and
  \[
    P + I + \lambda C \ge P + \lambda(m - 1) > (2m - r + \lambda) + \lambda(m - 1) = 2m - r + \lambda m. \qedhere
  \]
\end{itemize}
\end{proof}

\begin{example}[Rank-two path and star witnesses]\label{ex:path-five}
Write $x = x_1$, $y = x_2$, and $h = x y x^{-1} y$ ($K=2$).
\begin{enumerate}
  \item On the rank-two path $p_1 = 0, p_2 = 1$ ($m=2, r=1$), Theorem~\ref{thm:main} gives maximum $3(2)-1 = 5$, attained for all $k\ge 0$ by
  \begin{align*}
    R(2) &= \bigl(h x^{-1} h^{-1},\ x (y x) y^{-1} (y x)^{-1}\bigr) \\
         &= \bigl(x y x^{-1} y x^{-1} y^{-1} x y^{-1} x^{-1},\ x y x y^{-1} x^{-1} y^{-1}\bigr)
  \end{align*}
  of total reduced length $9 + 6 = 15 = 6(2)+3$ ($2$ inversions, $1$ right product, and $2$ conjugations). With empty labels $w_1=w_2=1$, the same shape and minus signs give $(x^{-1}, x y^{-1})$, which costs only $3$ moves by Lemma~\ref{lem:sign}.
  \item On the rank-two star $p_1 = p_2 = 0$ ($m=2, r=2$), the maximum is $3(2)-2 = 4$, attained for all $k\ge 0$ by $\bigl(h x^{-1} h^{-1},\ (h y x) y^{-1} (h y x)^{-1}\bigr)$ of total reduced length $9 + 13 = 22 = 6(2)+7(2)-4$ ($2$ inversions, $0$ products, and $2$ conjugations), whereas empty labels give $(x^{-1},y^{-1})$ of cost $2$.
\end{enumerate}
\end{example}

\subsection{A boundary case with the root retained}\label{subsec:retained-root}

Instead of deleting $x_0\mapsto 1$, one may keep the root generator $x_0$ in $F_{m+1} = F(x_0,x_1,\dots,x_m)$, retain pre-deletion edge relators $\widetilde{R}_i^+ = x_i \tilde{w}_i x_{p_i}^{-1} \tilde{w}_i^{-1}$ or $\widetilde{R}_i^- = x_{p_i} \tilde{w}_i x_i^{-1} \tilde{w}_i^{-1}$ ($\tilde{w}_i \in F_{m+1}$, $0\le p_i<i$), and adjoin an extra first row $R_0 \in F_{m+1}$. When $R_0 = x_0$, every edge $i\in\{1,\dots,m\}$ has an already-solved parent row $p_i\in\{0,\dots,i-1\}$, so applying the non-root rows of Table~\ref{tab:sweep-cases} reduces $(x_0,\widetilde{R}_1,\dots,\widetilde{R}_m)$ to $(x_0,x_1,\dots,x_m)$ in at most $3m$ strict ordinary moves.

\begin{proposition}\label{prop:retained-root}
Let $\widetilde{R} = (\widetilde{R}_1,\dots,\widetilde{R}_m) \in F_{m+1}^m$ be a pre-deletion rooted word-labelled tree ($0\le p_i<i$), set $N = \ncl{\widetilde{R}_1,\dots,\widetilde{R}_m}_{F_{m+1}}$, and let $a \in F_{m+1}$.
\begin{enumerate}
  \item Suppose $a^{-\sigma} x_0 \in N$ for some sign $\sigma \in \{+1,-1\}$---a condition that holds automatically whenever the edge quotient $F_{m+1}/N$ is infinite cyclic and $a$ has total exponent sum $\sigma \in \{+1,-1\}$. If $a^{-\sigma} x_0 = \prod_{s=1}^L g_s \widetilde{R}_{i_s}^{\eta_s} g_s^{-1}$ ($g_s\in F_{m+1}$, $i_s\in\{1,\dots,m\}$, $\eta_s\in\{+1,-1\}$), then $(a,\widetilde{R}_1,\dots,\widetilde{R}_m)$ reduces to $(x_0,x_1,\dots,x_m)$ in at most $3m + 5L + (1-\sigma)/2$ strict ordinary moves.
  \item For some noncyclic edge quotients total exponent sum $+1$ does not suffice. On the one-edge tree on $F(x,y)$ with $\widetilde{R}_1 = x (y x) y^{-1} (y x)^{-1}$ (imposing $x y x = y x y$) and $a = x^{-5}(x y)^3$ of total exponent sum $-5 + 6 = 1$, the balanced pair $\bigl(a,\ \widetilde{R}_1\bigr)$ surjects onto the alternating group $A_5 \le S_5$ and therefore presents a nontrivial group.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), note first that each edge relation equates $x_i$ to a conjugate of $x_{p_i}$ in $F_{m+1}/N$, so $(F_{m+1}/N)^{\mathrm{ab}} \cong \Z$ with every generator mapping to the image of $x_0$. When $F_{m+1}/N$ is itself cyclic, the abelianization map $F_{m+1}/N \to \Z$ is an isomorphism, so total exponent sum $\sigma\in\{\pm 1\}$ implies $a^\sigma \equiv x_0 \pmod N$. Given $a^{-\sigma} x_0 = \prod_{s=1}^L g_s \widetilde{R}_{i_s}^{\eta_s} g_s^{-1}$, first invert row~$0$ if $\sigma = -1$ (at cost $(1-\sigma)/2 \in \{0,1\}$) so that row~$0$ holds $a^\sigma$. Then for each factor $s = 1,\dots,L$, append $g_s \widetilde{R}_{i_s}^{\eta_s} g_s^{-1}$ on the right of row~$0$ while restoring donor row $i_s \ge 1$ by (i)~inverting row $i_s$ if $\eta_s = -1$, (ii)~conjugating row $i_s$ by $g_s$, (iii)~right multiplying row~$0$ by row $i_s$, (iv)~conjugating row $i_s$ back by $g_s^{-1}$, and (v)~re-inverting row $i_s$ if $\eta_s = -1$ ($3$ moves when $\eta_s = +1$, $5$ moves when $\eta_s = -1$). After all $L$ factors, row~$0$ holds $a^\sigma (a^{-\sigma} x_0) = x_0$ and rows $1,\dots,m$ remain $\widetilde{R}_1,\dots,\widetilde{R}_m$, so $3m$ further moves from Table~\ref{tab:sweep-cases} reach $(x_0,x_1,\dots,x_m)$ in at most $3m + 5L + (1-\sigma)/2$ moves.

For~(2), define a homomorphism $\rho \colon F(x,y) \to S_5$ (composing permutations right to left) by
\[
  \rho(x) = (1\,2\,3\,4\,5), \qquad \rho(y) = (1\,3\,5\,4\,2).
\]
Direct evaluation gives $\rho(x y) = (1\,4\,3)$ and
\[
  \rho(x y x) = (1\,4\,3)(1\,2\,3\,4\,5) = (1\,2)(4\,5) = (1\,3\,5\,4\,2)(1\,4\,3) = \rho(y x y),
\]
so $\rho(\widetilde{R}_1)=\mathrm{id}$. The orders of $\rho(x)$ and $\rho(xy)$ also give $\rho(x^{-5}(xy)^3)=\mathrm{id}$. Both generators are even and the image is transitive. The conjugates of $(1\,4\,3)$ by $\rho(x)$ and $\rho(x)^{-1}$ have supports $\{2,5,4\}$ and $\{5,3,2\}$. They fix $1$ and act transitively together on the remaining four letters. The stabilizer of $1$ therefore has order divisible by $4$ and by $3$. The image has order divisible by $60$ and lies in $A_5$, so it equals $A_5$. This proves~(2).
\end{proof}

\section{Relation to earlier work and open problems}\label{sec:literature}

Harlander and Rosebrock~\cite[\S1, arXiv p.~1]{HR2015} associate $x_i w=w x_j$ to an edge from $i$ to $j$ with nonempty label. With $i$ the child, this gives $R_i^+$ in~\eqref{eq:rows}. Under the alternative convention $w x_{\mathrm{src}} w^{-1} x_{\mathrm{dst}}^{-1}$, with source the parent and destination the child, the row is $(R_i^+)^{-1}$. If the parent is deleted this is $x_i^{-1}$, costing one inversion. Christmann and de Wolff~\cite[Theorems~1.1--1.2, pp.~2--3]{CW2014} bound the size of an initial vertex set for propagation in interior reduced connected labelled oriented graphs, with sharp examples among trees. Their complexity measures vertex reachability.

Shehper et al.~\cite[\S9.3, pp.~46--47]{Shehper2024} prove a qualitative result for unknot diagrams. Their Lemma~15 concerns a deficiency-one presentation of $\Z$, Theorem~16 allows a word of total exponent sum $\pm1$ after omitting one Wirtinger relator, and Remark~17 discusses iteration with word labels. For a genuine unknot diagram the edge quotient after that omission is cyclic, so Proposition~\ref{prop:retained-root}(1) applies. Part~(2) exhibits one noncyclic edge quotient where the exponent condition alone fails. It gives no universal obstruction for noncyclic groups.

This distinction matters for the example in~\cite[Theorem~1.4 and \S3]{MMS2002}. Shehper et al.~\cite[pp.~44--46, Figure~24, Remark~14 and Appendix~F on p.~54]{Shehper2024} explain that the thirteenth relation should use $x_4$ in place of $x_5$ as conjugator. After the misprint, different omissions can give different groups. Cutting the cycle and setting a root generator to one still yields a tree in either case. This test says nothing about replacing the root by an arbitrary added word.

Bridson~\cite[Introduction and Theorem~A, p.~2]{Bridson2015} gives lower bounds even with a dihedral move that appends a conjugated signed donor in one step. This pricing lets a positive interior row append $waw^{-1}$ directly. Our total cost argument uses separate moves. Lackenby~\cite[Theorems~1.2 and~1.3, pp.~2 and~4]{Lackenby2026} gives a stable upper bound and an ordinary existence result for thickenable presentations. MacManus and Vankov~\cite[Corollary~D, p.~4]{MV2026} state that for any recursive function of the total relator length, some balanced two-relator presentations of the trivial group admit no reduction within that bound. These comparisons supply context only.

\begin{remark}[Scope limits and open problems]\label{rem:ac-open}
The cost theorems assume that the tree representation~\eqref{eq:rows} is given. They leave open the exact costs of general individual mixed-sign tuples. They supply neither a conversion of arbitrary balanced presentations into trees nor a general destabilization theorem. The ordinary and stable Andrews--Curtis problems, including $\mathrm{AK}(3)$, lie outside these conclusions, as do slice and ribbon questions.
\end{remark}

\section{Verification and reproducibility}\label{sec:checks}

The quantitative proofs are algebraic. The following checks address the construction, examples and proof boundaries.

\subsection{Boundary between Lean reachability and quantitative paper proofs}\label{subsec:formal-scope}

A private Lean~4.34.1 project (Mathlib \texttt{d13f23b7}) has the following specification and theorem in the namespace \texttt{Frontier.CBridge}.
\begin{flushleft}
\small\ttfamily
Spec.Universal\_WordLOT\_FixedRank\_ACTrivial\_Stmt\\
Proofs.universal\_wordLOT\_fixedRank\_acTrivial
\end{flushleft}
\noindent They correspond to \texttt{Statements.lean}, lines~66--85 and~188--191, and \texttt{Proofs.lean}, lines~29--184. For each zero-based index $j$ the child is $j+1$ and the parent is at most $j$. The Boolean value true gives the minus row. The conclusion is a forward path from the root-deleted tuple to the ordered basis in the reflexive transitive closure of strict moves at $k=0$. For a negative root child the Lean proof conjugates before inversion, which gives the same result as Table~\ref{tab:sweep-cases}. The archived check reports \texttt{lean4lean} replay. We performed no new Lean build for this revision.

Two related Lean~4.37.1 projects have different aims. The forest project counts edges under a surjection onto $F_2$ with prescribed root images. The Fibonacci marking project uses the alternative inverse representative discussed in Section~\ref{sec:literature}.

The earlier Lean theorem has no move counters. Theorem~\ref{thm:main}, Lemmas~\ref{lem:sign} and~\ref{lem:aff}, Corollary~\ref{cor:weighted} and Proposition~\ref{prop:retained-root} have no corresponding quantitative Lean proofs in the materials reviewed.

\subsection{Deterministic computational checks}\label{subsec:computational-checks}

We ran the following checks with Python~3.12.3 using standard-library arithmetic and freely reduced words.
\begin{enumerate}
  \item \emph{Sweeps.} Enumerate $0\le m\le 5$, all $0\le p_i<i$, all signs, $k=2$ and two label templates, the empty word and $x_m x_i x_1^{-1}x_i^{-1}x_1 x_m x_m^{-1}$ on each existing row. The $8{,}566$ tapes reached the ordered endpoint and agreed with erasing the root before the sweep. They used $43{,}354$ conjugations, $20{,}898$ inversions and $22{,}456$ products, with counts as in Table~\ref{tab:sweep-cases}. Separate negative controls reject a self-parent, a two-cycle and two incorrect noncommuting sweeps.
  \item \emph{Affine and abelian checks.} For $2\le m\le 5$ and $K\in\{2,2^{2m-r}+1\}$, all $304$ cases verified the affine images, the lengths at $K=2$ and reduction with $k=2$. In ranks two and three with $k=0,1$, bidirectional search on integer row matrices enumerated all $994$ shortest signed addition and negation histories on $112$ inputs. They obeyed Lemma~\ref{lem:sign}. On the all-minus histories, branching over product sides and inserting a unit column at every possible row and time gave $35{,}718$ columns. The first $m$ output entries passed the modulus tests of Lemma~\ref{lem:aff}, including the first-row test.
  \item \emph{Rank-two distances.} Retain integer abelianization in $\Z^{2+k}$ and reduce the affine translations modulo $4E$. The integer factor is infinite. At each scalar the coordinate sum determines the second translation coordinate from the first. Thus there are $6\cdot16=96$ admissible affine conjugators, covering every word image. With inversions, all signed products on either side and these conjugators, the radius-two ball at the star witness misses the radius-one ball at the target. For the path witness the two radius-two balls are disjoint. The moves are reversible, and the sweeps give the matching upper bounds. This checks costs four and five for $k=0,1,2,3$ without restricting the integer coordinates.
  \item \emph{Boundary checks.} We replayed Examples~\ref{ex:cyclic-order}--\ref{ex:one-step-child}, a donor chain passing through a reserved gap on a padded row, $17$ inverse-row stars, and all $392$ choices of cut and erased root in the two $14$-cycles of Section~\ref{sec:literature}. We also checked the order-$60$ image in Proposition~\ref{prop:retained-root}. Earlier tests used $574$ benchmark pairs from a local selection of the Caltech and SAIR challenge~\cite{SAIR2026} and eight additional pairs as labels only ($1{,}164$ tapes). For the P1 comparison see Gaur's census~\cite{Gaur2026}. Two local knot diagram arrays drawn from the project's work on the Dunfield--Gong examples~\cite[\S1]{DG2025} gave $648$ and $722$ cut-and-root tapes over both sign conventions. These tests concern the resulting trees alone.
\end{enumerate}

\raggedright
\bibliographystyle{amsplain}
\bibliography{references}

\end{document}